\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,top=1.02in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{graphicx,booktabs,array,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\definecolor{ink}{HTML}{163858}
\definecolor{sea}{HTML}{00665F}
\definecolor{ocher}{HTML}{A54B14}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,bookmarksnumbered=true,pdfauthor={Mingchang Liu}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Mingchang Liu}
\date{}

\title{Partition bounds for GHZ distribution\\ to three terminals}
\hypersetup{pdftitle={Partition bounds for GHZ distribution to three terminals}}
\begin{document}
\maketitle
\begin{abstract}
Three laboratories want to share a GHZ state using Bell pairs on
the edges of a network. We prove that the terminal partition bound
is exact for every finite plane network with the three terminals
on one face. The helpers may form arbitrarily large cycles.
For rational capacities a finite block attains the bound exactly.
On Nilsson's crossed seven-site network the partition bound is four
bits per use. We lower the upper bound on the reliable rate from
\(95/24\) to \(31/8\), leaving \(1/24\) above the known construction.
The converse tests the same operation on four inputs with selected
Bell pairs replaced by independent maximally mixed halves.
\end{abstract}

\section{Introduction}
What difference does a laboratory at a crossing make?
The three terminals in Figure~\ref{fig:two} want to share
copies of the Greenberger--Horne--Zeilinger state
\[
          (|000\rangle+|111\rangle)/\sqrt2 .
\]
The laboratories may perform local operations and communicate
classically (LOCC). Only on the left can a helper act jointly
on the four links at the crossing.

Both networks have a partition bound of four bits per use.
The left network attains it. On the right, the limiting loss
is at least \(1/8\) bit per use even with subexponential success
probability, provided conditional squared fidelity tends to one.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
 thicklink/.style={draw=ink,line width=1.85pt},
 thinlink/.style={draw=sea,line width=.82pt},
 term/.style={circle,inner sep=0pt,minimum size=6.5mm,fill=ink,text=white},
 site/.style={circle,inner sep=0pt,minimum size=5.5mm,fill=white,
              draw=sea,line width=.9pt},font=\small]
\foreach \x/\o in {0/1,6.9/0}{
 \begin{scope}[xshift=\x cm]
 \coordinate (A) at (0,3.25);
 \coordinate (B) at (-2.64,0);
 \coordinate (C) at (2.64,0);
 \coordinate (s) at (-1.32,1.625);
 \coordinate (r) at (1.32,1.625);
 \coordinate (q) at (-.92,0);
 \coordinate (p) at (.92,0);
 \draw[thicklink] (A)--(s)--(B)--(q)--(p)--(C)--(r)--cycle;
 \draw[thinlink] (r)--(s) (s)--(p);
 \draw[thinlink,preaction={draw=white,line width=4.5pt}] (q)--(r);
 \foreach \v in {A,B,C} \node[term] at (\v) {\(\v\)};
 \foreach \v in {p,q,r,s} \node[site] at (\v) {\(\v\)};
 \ifnum\o=1
  \node[site] at (0,.6674) {\(o\)};
  \node at (0,-.68) {With a central helper};
 \else
  \node at (0,-.68) {Independent crossing links};
 \fi
 \end{scope}}
\begin{scope}[yshift=-1.29cm,font=\footnotesize]
 \draw[thicklink] (1.27,0)--++(.72,0) node[right,text=black]{2 Bell pairs};
 \draw[thinlink] (4.18,0)--++(.72,0) node[right,text=black]{1 Bell pair};
\end{scope}
\end{tikzpicture}
\caption{The filled vertices are terminals. The helper \(o\) subdivides
\(sp\) and \(rq\). The right graph is planar (draw \(rq\) outside)
but no embedding puts all terminals on one face (Section~\ref{sec:close}).}
\label{fig:two}
\end{figure}

\subsection{Rates and partition bounds}
Let \(G=(V,E)\) be a finite undirected multigraph with distinct
terminals \(T_0,T_1,T_2\). All other vertices are helpers.
At block length \(b\) the ends of edge \(e\) share
\(\lfloor bc_e\rfloor\) independent Bell pairs
\((|00\rangle+|11\rangle)/\sqrt2\), where \(c_e\ge0\).
Local ancillas and classical communication are free. The target is
\[
       |\mathrm{GHZ}_K\rangle=K^{-1/2}\sum_{i=1}^K|i,i,i\rangle
\]
at the three terminals. Logarithms are to base two. The reliable rate
\(R(G,c)\) is the supremum of \(\liminf_{b\to\infty}(\log K)/b\)
for trace-preserving LOCC protocols whose squared fidelity to this
target tends to one.

For a partition of \(V\) count the capacity of each edge crossing
between parts once. Let \(\lambda_i\) be the minimum for two parts
separating \(T_i\) from the other terminals. Let \(\mu\) be the
minimum for three parts with one terminal each. In both minima the
helpers can be placed freely. Define
\begin{equation}\label{eq:tau}
 R_*=\min\{\lambda_0,\lambda_1,\lambda_2,\mu/2\}.
\end{equation}
Grouping laboratories gives \(R(G,c)\le R_*\).
Section~\ref{sec:part} recalls the finite inequalities, including
the factor \(1/2\) in the last term.

\begin{theorem}\label{thm:plane}
If \(G\) has a plane embedding with all three terminals incident
to one face, then \(R(G,c)=R_*\). For rational capacities a
deterministic LOCC protocol attains \(R_*\) exactly at a finite
block length.
\end{theorem}

The facial boundary may visit a vertex more than once. The proof
places three marks in a planar dual and turns the partition inequalities
into length bounds. A metric extension assigns coordinates to the dual
vertices. A failure of extension would force a forbidden minor.
The coordinates specify a finite protocol using alternating bilinear
forms. The protocol works also when the helpers induce large cyclic
components.

Our converse for the second network allows a trace-nonincreasing
map \(\rho\mapsto\sum_s K_s\rho K_s^*\), where
\(K_s=\bigotimes_{v\in V}K_{v,s}\) and \(\sum_s K_s^*K_s\le I\).
One can refine locally discarded systems into additional branches.
Let \(p\) be the probability of acceptance and \(F\) the squared
fidelity
\(F=\langle\mathrm{GHZ}_K|\rho_{\rm acc}|\mathrm{GHZ}_K\rangle\)
of the normalized accepted output. We take the terminal outputs
to have dimension \(K\) and refine away all remaining systems.
Local projection onto the target spaces in a larger output preserves
\(pF\) and can only decrease \(p\), so the bound on \(KpF/\sqrt p\)
also applies before projection. At \(p=0\) we take weighted
overlaps to be zero. The
product Kraus condition includes every accepted part of an LOCC
protocol. We do not require a separable implementation of the
complementary event.

\begin{theorem}\label{thm:cross}
On the right network of Figure~\ref{fig:two}, for every positive
integer \(b\) and every such product Kraus map of success probability
\(p>0\),
\begin{equation}\label{eq:cross}
             K\sqrt p\,F\le 2^{31b/8}.
\end{equation}
In particular the reliable rate is at most \(31/8\).
\end{theorem}

Thus keeping \((\log K)/b\) a fixed distance above \(31/8\) forces
exponential decay of \(\sqrt p\,F\). The proof compares the same
accepted map on four other inputs. Each comparison replaces certain
Bell pairs by independent maximally mixed halves. In one comparison even
the edge \(pq\) is removed. Keeping the two ends separate in that
comparison will let us bound a matrix trace norm.

\subsection{The two examples}
For the right network write \(a,b',c\) for the part labels of
\(A,B,C\) and use the helper names for their labels. Write
\([uv]=1\) when the labels differ and \(0\) otherwise. The
crossing weight is
\[
 2\big([ar]+[as]+[b's]+[b'q]+[cp]+[cr]+[pq]\big)
       +[rs]+[sp]+[rq].
\]
In a binary cut two edge-disjoint outer paths from the isolated
terminal to the others already cost four. Isolating that terminal
attains four. With three distinct terminal labels, the outer cycle
has at least three changes. If it has exactly three, its labels
occupy three consecutive runs. The inner path \(p,s,r,q\) must
then have at least two changes. Indeed, if all four helpers have
one label the outer cycle has at least four changes. With just
one inner change, the possible splits are \(p|srq\), \(ps|rq\)
and \(psr|q\). In the middle split the outer helper order
\(s,q,p,r\) alternates, forcing four changes. In the first split
each path \(rAs\) and \(sBq\) has equal end labels. Thus each has
zero or two changes, and zero on both would force \(a=b'\). There is already a change
at \(pq\) and at least one across \(C\). The last split follows
by reflection. Thus \(\mu\ge8\), with equality by putting every
helper with \(A\).

Adding the central helper cannot decrease any partition minimum,
since a subdivided path still pays at least once when its endpoints
have different labels. The same isolating cuts and the assignment
of all helpers to \(A\) give equality. This proves the asserted
comparison using Theorems~\ref{thm:plane} and~\ref{thm:cross}.

\subsection{Previous results}
Nilsson \cite[Corollary~21]{Nilsson} proves equality with the partition bound for
three terminals when each connected component induced by the helpers
has at most three vertices. Qian \cite[Theorem~2(d)]{QianForest} proves equality
for three terminals when the helpers induce a forest. Theorem~\ref{thm:plane}
uses the placement of the terminals in an embedding. The left graph
in Figure~\ref{fig:two} has a connected set of five helpers containing
cycles. Conversely, the forest hypothesis needs no plane embedding.
The common-face hypothesis also occurs in Okamura and Seymour's
theorem on routing pairwise demands \cite{OS}. Here the terminals
seek one common state, and the three-part partition adds a
constraint beyond the ordinary cuts.

Nilsson's stabilizer protocol \cite[Theorem~17]{Nilsson} gives \(23/6\)
on the right graph. This rate is optimal when the helpers use
stabilizer operations, even with unrestricted recipients
\cite[Theorem~6]{NilssonHelpers}. Qian \cite[Theorem~1(a)]{QianCross} has already excluded the
value four for unrestricted operations. In our notation the estimate
at these capacities is \(Kp^{1/4} F\le2^{95b/24}\).
Theorem~\ref{thm:cross} reduces the interval for the reliable rate to
\[
                  \frac{92}{24}\le R(G,c)\le\frac{93}{24}.
\]
Neither finite estimate dominates the other. With
\(\sigma=-b^{-1}\log p\) and \(F>0\), their joint conclusion is
\[
 \frac{\log(KF)}{b}\le
       \min\left\{\frac{31}{8}+\frac{\sigma}{2},
                   \frac{95}{24}+\frac{\sigma}{4}\right\}.
\]
Our estimate is stronger for \(\sigma<1/3\) and Qian's for
\(\sigma>1/3\). The singleton cut already gives \(KF\le2^{4b}\).
Together these estimates give
\[
          b^{-1}\log(KF)\le\min\{4,31/8+\sigma/2\}.
\]
Thus at rate four with \(F\to1\), the lower bound on the success exponent
increases from \(1/6\) to \(1/4\).

Nilsson \cite[\S8.5]{Nilsson} compares the operation on different
inputs. Qian \cite{QianCross} uses four modified inputs, retaining
the Bell state on \(pq\) in all four.
Our choice in Section~\ref{sec:four} leaves the two ends of \(pq\)
independent in the fourth input. This lets us use two different
matrix representations of the central part of the network.

\section{The partition converse}\label{sec:part}

We recall the three-terminal case of Qian's finite partition
converse \cite[Theorem~1(a)]{QianForest}. For earlier capacity
bounds see \cite{IRT,Nilsson}. The estimate on products of rows
below follows Shekhar and Elkouss \cite[Theorem~2.2 and \S8]{SE}.

Across a binary cut with \(L_i\) Bell pairs each pure output branch
has Schmidt rank at most \(2^{L_i}\). Since the target is maximally
entangled of rank \(K\) across the cut, \(KF\le 2^{L_i}\) on
averaging the accepted branches.

For a three-part partition, group the laboratories in each part.
Absorb the pairs internal to each group into its local maps.
Inserting those pairs is a product isometry across the groups
and preserves the Kraus inequality. Write
\(a,b',c\) for the dimensions on the three intergroup links, using
dimension one for a missing link. With \(L\) crossing Bell pairs,
\(ab'c=2^L\). Contracting this triangle against three unit vectors
gives \(2^{-L/2}\) times the trace of a product of three rectangular
matrices of Frobenius norm one. The absolute trace is at most one
by Cauchy--Schwarz and submultiplicativity.

Let \(A_s,B_s,C_s\) be the three local factors in a refined accepted
branch, with any discarded systems resolved in a product basis.
Write \(b_{si}\) for its unnormalized amplitude at \(iii\) and
\(\|\cdot\|_2\) for the Frobenius norm. The preceding bound on each
triple of rows and H\"older's inequality give
\[
 J_s=\left(\sum_i|b_{si}|^{2/3}\right)^3
       \le 2^{-L}\|A_s\|_2^2\|B_s\|_2^2\|C_s\|_2^2 .
\]
The input dimension is \(2^{2L}\), so taking the trace of the
Kraus inequality gives \(\sum_s J_s\le 2^L\).

H\"older on the diagonal, followed by Cauchy--Schwarz across
branches, now gives
\[
 KpF=\sum_s\left|\sum_i b_{si}\right|^2
 \le\sum_s J_s^{1/2}\left(\sum_i|b_{si}|^2\right)^{1/2}
 \le (2^L p)^{1/2}.
\]
Thus \(K^2pF^2\le2^L\). The inequalities extend to countably many
branches by taking increasing partial sums. Since the unnormalized
target weight \(pF\) and \(p\) are continuous in the map, the
bounds also pass to limits. Minimizing over partitions for
\(p=1,\ F\to1\) proves the converse in Theorem~\ref{thm:plane}.

\section{Three terminals on one face}\label{sec:plane}

To prove Theorem~\ref{thm:plane}, fix an embedding of \(G\) with
\(T_0,T_1,T_2\) incident with a common face. By Section~\ref{sec:part}
it remains to realize the rate \(R_*\) in \eqref{eq:tau} without
grouping any laboratories. The common face lets us interpret the
partition inequalities as lower bounds on lengths of paths and trees
in a dual graph. This argument applies even with cycles among the
helpers, outside the forest hypothesis of \cite[Theorem~2(d)]{QianForest}.

We will assign an alternating form to each face and take differences
across edges. Around a helper the differences telescope, which makes
the local measurements commute. One Bell pair realizes a difference
of rank two. To control these ranks, we first use the path and tree
bounds to assign a vector with three coordinates to each face.
We then use the distances between vectors to bound the ranks of
the corresponding differences of forms. We use Nilsson's Pauli
measurements and extend the construction of forms for triangular grids
\cite[Lemma~10 and \S\S6.2--6.4]{Nilsson}.

\subsection{Paths and trees in the dual}

If \(R_*=0\), use the empty protocol, clearing denominators when
the capacities are rational. Otherwise normalize by writing
\(\ell_e=c_e/R_*\). Every isolating cut now has weight at least
one, and every three-class terminal partition has crossing weight
at least two. The terminals
belong to one connected component. Discard every other component,
whose vertices can all receive the same label. We may also discard
loops at vertices of \(G\).

Draw three temporary arcs joining the terminals in pairs in the
common face, so that the triangle they form bounds an empty disk.
For this purpose choose one sector of the face at each terminal and
draw a three-arm star through these sectors. One can join two terminals
by a simple arc in the face and run the third arm up to its first
meeting with the interior of that arc. The boundary of a thin
neighborhood of the star, tapered to the terminals, supplies the
three arcs. Erase the star and take the empty disk as the exterior
face on the sphere. This construction allows repeated occurrences
on the original facial walk, and an arc may parallel an existing edge.
The temporary arcs carry no resources.

Take the plane dual of the augmented graph. Write \(h\) for the
exterior vertex and \(p_i\) for its neighbor across the arc opposite
\(T_i\). Delete \(h\) and its three incident edges. Denote the
remaining graph by \(H\) and give the edge dual to \(e\) length
\(\ell_e\). Its vertices represent the faces to be labeled. A dual
loop imposes no condition on their labels.

\begin{lemma}\label{lem:plane-dual}
The three marked vertices \(p_i\) are distinct. Every path in \(H\)
between two of them has length at least one. Every tree in \(H\)
containing all three has length at least two.
\end{lemma}

\begin{proof}
For \(\{i,j,k\}=\{0,1,2\}\), close a simple path from \(p_j\) to
\(p_k\) by the two edges through \(h\). The resulting Jordan curve
crosses each of the two temporary arcs incident with \(T_i\) once
and misses the third. It separates \(T_i\) from both other terminals.
If the two markers coincided, the two edges alone would give such a
curve crossing no original edge, contrary to connectedness. Each arc
is on the temporary triangle, so neither closing edge is a dual loop.
For distinct markers, all original edges crossing the separation are
dual to edges of the path. This proves the path bound.

Now take a tree containing the markers. Apply the same argument to the
three paths between them in the tree. Deleting the original edges
dual to the tree leaves the terminals in three distinct components,
since each terminal is isolated from the others by one of the curves.
Label each remaining component as a whole, respecting its terminal
if it has one. Only deleted edges can change labels, so the tree
costs at least two. This argument also covers a tree with one marker
on the path between the others.
\end{proof}

\subsection{Extending three prescribed face values}

Write \(e_0,e_1,e_2\) for the coordinate vectors of \(\mathbb R^3\)
and put
\[
 \mathcal C=\{u\in[0,1]^3:u_0+u_1+u_2\ge1\},
 \qquad \rho(u,u')=\tfrac12\|u-u'\|_1.
\]
The corners \(e_i\) are at distance one from one another. For
\(u\in\mathcal C\) the sum of its distances to the three corners is
\((3+\sum_i u_i)/2\ge2\). Thus an assignment which sends the markers
to the corners and does not increase edge lengths forces the path
and tree bounds of Lemma~\ref{lem:plane-dual}. For the tree bound
one sums distances from its median, the common vertex of the three
paths between pairs of markers.

For example, take a triangle with one Bell pair per side and the
three vertices as terminals. Here \(R_*=3/2\). Drawing the temporary
arcs parallel to its sides gives a dual \(H\) consisting of a central
vertex joined to each marker by an edge of length \(2/3\). The
central label \((1/3,1/3,1/3)\) meets all three bounds with equality.
In general there may be many interior faces, and the labels chosen
for them must also satisfy the bounds between neighbors. The next
lemma shows that the path and tree bounds suffice.

\begin{lemma}[Metric extension]\label{lem:plane-extension}
Let \(H\) be a finite graph with three distinct markers \(p_i\).
Suppose that adjoining a vertex \(h\) adjacent to all three markers
gives a planar graph. Give the edges of \(H\) nonnegative lengths
\(\ell\) satisfying the path and tree bounds of
Lemma~\ref{lem:plane-dual}. There is a map \(u:V(H)\to\mathcal C\)
such that
\begin{equation}\label{eq:plane-metric}
 u(p_i)=e_i,\qquad \rho(u(v),u(w))\le\ell_{vw}
 \quad\text{for every edge }vw.
\end{equation}
\end{lemma}

\begin{proof}
Assign a constant on each unmarked component and remove those
components. Add a triangle of fixed unit edges between the markers.
We can keep the drawing planar by drawing the triangle around the
star at \(h\). Keep \(h\) and the star in reserve for the planarity
argument, excluding them from all distances and length constraints.
The triangle makes the distance graph connected and all three
intermarker distances equal to one. A tree using just one unit edge
of the triangle must still join the third marker to an endpoint of
that edge along an original path. Two unit edges already cost two.
Thus both length bounds persist.

Let \(d\) denote the resulting distance, and set
\[
 d_i(v)=d(v,p_i),\qquad D(v)=d_0(v)+d_1(v)+d_2(v).
\]
Three shortest paths from \(v\) to the markers contain a connecting
tree in their union. Hence \(D(v)\ge2\), with equality at the markers.
Our proposed coordinates, before truncation at one, are
\begin{equation}\label{eq:plane-coords}
 u_i(v)=D(v)-d_i(v)-1.
\end{equation}
For increments between any two vertices,
\[
 \tfrac12\|\Delta u\|_1=
 \max\{|\Delta D|,|\Delta d_0|,|\Delta d_1|,|\Delta d_2|\}.
\]
Indeed the sum of the three increments is \(2\Delta D\), and
reversing the sign of the \(i\)-th gives \(2\Delta d_i\). These
choices and their negatives give all eight signed sums.
For these coordinates the edge estimate will follow if \(D\) is
\(1\)-Lipschitz. This can fail on the given lengths. For example,
on a pendant edge leading away from all three markers the increase
in \(D\) is three times the edge length. We first reduce to length
vectors for which there is no freedom to perturb the tight constraints.

\paragraph{Reduction to extreme lengths.}
Regard the lengths of the original edges as variables. Impose
nonnegativity and the bounds for all simple marker paths and
connecting trees, leaving the three added lengths fixed. The system
is finite. Existence of a map as in \eqref{eq:plane-metric} is
preserved under increasing lengths. It is also preserved under
convex combinations, by taking the same combination of the maps.

If the tight rows do not have full column rank, move along a nonzero
direction annihilating them. Small moves in both directions are
feasible. At each finite endpoint of the feasible interval the rank
increases, since a newly tight row changes along the direction.
For two finite endpoints take their convex combination. If one end
is infinite, the direction towards it is coordinatewise nonnegative,
so the original vector dominates the finite endpoint. Nonnegativity
rules out two infinite ends. Iterating this reduction leaves only
systems of full tight rank.

Fix such a system and contract all zero edges, keeping parallel edges
distinct. No markers are identified. A path or tree projects to a
connected subgraph which can be pruned, and one in the quotient
expands using only zero-cost edges within the contracted components.
Thus a two-sided feasible perturbation of the positive lengths in the
quotient would lift to one before contraction, contrary to full rank.
In particular no positive variable loop remains. The drawing with
\(h\) remains planar, and any solution on the quotient pulls back
by assigning a common value to each contracted component.

\paragraph{Two shortest paths through a vertex.}
Recompute \(d_i,D\) for these lengths. Call a vertex \(x\) tight if
\(D(x)=2\). Say that index \(i\) is active at \(v\) if some tight
vertex \(x_i\) satisfies
\[
 d_i(x_i)=d(x_i,v)+d_i(v).
\]
Thus a shortest path from \(x_i\) to \(p_i\) can pass through \(v\).
We claim that at least two indices are active at every nontight \(v\).

Such a vertex is unmarked and has at least one incident edge. All
incident lengths are positive variables. Each occurs in an equality
path or tree, for otherwise its length alone could be perturbed in
both directions. On a path of length one between markers both endpoint
indices are active, witnessed by the opposite endpoints. A connecting
tree of length two has no dispensable edges. Its three branches from
the median \(x\) have lengths summing to two. Since \(D(x)\ge2\),
all three are shortest paths and \(x\) is tight. This includes a
branch of length zero if the median is a marker. A nontight \(v\)
in this tree lies inside a branch, whose index is active there.

If only \(i\) were active, each equality constraint meeting \(v\)
would use two edges of a shortest branch to \(p_i\). Perturb each
incident length by
\[
 \varepsilon\,\frac{d_i(w)-d_i(v)}{\ell_{vw}}
 \qquad\text{on }vw .
\]
The coefficients are all \(1\) or \(-1\), and each tight sum using
them contains one of each sign. For sufficiently small
\(|\varepsilon|\) the slack inequalities remain satisfied. This
nonzero two-sided perturbation proves the claim by contradiction.

\paragraph{The role of planarity.}
Suppose that for some \(v,y\)
\begin{equation}\label{eq:plane-bad}
 D(v)>D(y)+d(v,y).
\end{equation}
Then \(s=D(v)-2>0\). We will construct a \(K_{3,3}\) minor using
two active indices at \(v\) and the reserved vertex \(h\).
Put \(f_i(z)=d_i(z)-d_i(v)\). At \(y\) the three values sum to
less than \(-d(v,y)\), while each is at least \(-d(v,y)\). Thus
every pair has strictly negative sum.

In a single shortest path tree rooted at \(y\), take the paths
\(Y_a\) to \(p_a\), and write \(Y=\bigcup_a Y_a\). Along \(Y_a\)
the function \(f_a\) decreases by the length traveled and any
other \(f_b\) can increase by at most that length. Consequently
\begin{equation}\label{eq:plane-tails}
 f_a(z)+f_b(z)<0,\qquad f_b(z)>-s
 \quad(z\in Y_a,\ b\ne a).
\end{equation}
The second assertion follows by subtracting the negative sum of
the two indices other than \(b\) from the total
\(D(z)-D(v)\ge-s\).

For each of two active indices \(i\) choose a shortest path from
\(v\) to its tight witness \(x_i\). On this path
\(f_i(z)=d(v,z)\), so \(f_i(z)+f_b(z)\ge0\) whenever \(b\ne i\).
This excludes the path from every \(Y_a\), by the first inequality
in \eqref{eq:plane-tails}. Moreover the total at \(x_i\) is \(-s\),
so \(f_j(x_i)\le-s\) for every \(j\ne i\), by subtracting the sum
of the other pair.

For each \(j\) choose one of the two active indices \(i\ne j\).
From \(x_i\) follow a shortest path to \(p_j\). Along this path
\(f_j\le-s\), so by \eqref{eq:plane-tails} every contact with \(Y\)
lies on \(Y_j\) alone. In particular the suffix \(A_j\) of \(Y_j\)
that belongs to no other root path contains \(p_j\) and is nonempty.
The vertices shared by at least two root paths form a connected
subtree \(B\) containing \(y\), adjacent to all three suffixes.

Take the two paths from \(v\) to the witnesses together with the
three paths from the witnesses stopped just before first contact
with \(Y\). Their union \(C\) is connected, disjoint from \(Y\),
and adjacent to every \(A_j\). The stopped paths may intersect
one another. Contracting the six disjoint connected sets
\[
 B,\ C,\ \{h\} \qquad\text{and}\qquad A_0,\ A_1,\ A_2
\]
now gives all the edges of \(K_{3,3}\), since \(h\) is adjacent
to each \(p_j\). This contradicts planarity and rules out
\eqref{eq:plane-bad}.

\paragraph{The coordinates.}
We have proved that \(D\) is \(1\)-Lipschitz for the reduced lengths.
In \eqref{eq:plane-coords}, \(u_i=d_j+d_k-1\ge0\) by the distance
between \(p_j\) and \(p_k\). The corner values are as prescribed and
\(\sum_i u_i=2D-3\ge1\). By the signed-sum formula following \eqref{eq:plane-coords},
each term in the maximum is bounded by the distance. Truncating coordinates
at one preserves the lower bound on their sum and can only decrease
the distance between labels. This proves \eqref{eq:plane-metric}
and finishes the reduction.
\end{proof}

\subsection{Alternating forms on the whole grid}

Apply Lemma~\ref{lem:plane-extension} to the dual graph of
Lemma~\ref{lem:plane-dual}, with the deleted exterior vertex as
\(h\). First suppose the capacities are rational. Then \(R_*\)
and the lengths \(\ell_e\) are rational. Expressing each edge
constraint in \eqref{eq:plane-metric} by its eight signed sums gives
a nonempty bounded rational polytope. Choose a vertex and let \(N\)
clear the denominators of its coordinates and of all \(\ell_e\).
In fact, with \(f=|V(H)|\) and \(q\) a common denominator of the
lengths, one can take \(N\le q\,6^{3f/2}\). Choose \(3f\)
independent tight equations with integral coefficient matrix \(A\),
using right sides \(2\ell_e\) for the edge constraints. Each row has
Euclidean norm at most \(\sqrt6\), so Hadamard's inequality and
Cramer's rule give the choice
\(N=q|\det A|\) with the stated bound.

The face values \(t(v)=Nu(v)\) lie in the grid
\[
 \mathcal T_N=\{t\in\{0,\ldots,N\}^3:\textstyle\sum_i t_i\ge N\}.
\]
They satisfy
\begin{equation}\label{eq:plane-grid}
 t(p_i)=Ne_i,\qquad \|t(v)-t(w)\|_1\le2N\ell_e
\end{equation}
across the edge dual to \(e\). We need one family of forms compatible
with every pair of neighboring labels. Nilsson's construction for
triangular grids pairs a single relation among three lists of
coefficient functionals \cite[\S6.4, Lemma~11]{Nilsson}. The excess
\(\sum_i t_i-N\) here can be as large as \(2N\). We choose one
pairing over a finite extension field to handle all relation spaces,
including those at grid points not used by the drawing.

Fix a positive integer \(d\) with \(2^d>2N(N+1)^3\) and set
\(\mathbb F=\mathbb F_{2^d}\). For a space \(X\) of dimension
\(2N\) over \(\mathbb F\), put \(Y=X^*\oplus X^*\) and
\(V=X\oplus Y\). Write \(v=(x,y_0,y_1)\) and define
\[
 B_i(v,v')=y'_i(x)+y_i(x')\quad(i=0,1),\qquad B_2=0.
\]

\begin{lemma}\label{lem:plane-grid}
There are alternating forms \(F_t\) on \(V\), indexed by
\(t\in\mathcal T_N\), with
\[
 F_{Ne_i}=B_i,\qquad
 \operatorname{rank}_{\mathbb F}(F_t-F_{t'})
          \le 2\|t-t'\|_1 .
\]
\end{lemma}

\begin{proof}
Let \(E\) be the dual of the polynomials in \(z\) of degree less
than \(N\) over \(\mathbb F\). Use three flags \(E_i(a)\subset E\)
of dimension \(a\), for \(0\le a\le N\). Their spanning lists
are the first \(a\) coefficient functionals in ascending powers of
\(z\), in descending powers of \(z\) starting at \(N-1\), and in
ascending powers of \(z+1\), respectively.
When \(a+b+c=N\), the spaces \(E_0(a),E_1(b),E_2(c)\) sum directly
to \(E\). Indeed a polynomial annihilated by all three is divisible
by \(z^a(z+1)^c\) and has degree below \(N-b=a+c\).
Enlarging the lists preserves spanning. Therefore the summation map
\[
 \bigoplus_{i=0}^2 E_i(t_i)\longrightarrow E
\]
is onto for each \(t\in\mathcal T_N\), and its kernel \(R_t\)
has dimension \(\sum_i t_i-N\).

We claim that a single bilinear form \(J\) on \(E^3\), zero within
each coordinate summand, restricts to a nonsingular form on every
\(R_t\). No symmetry is imposed on \(J\). To see this first for
one \(t\), choose a basis of \(R_t^*\) among the restrictions of
single-coordinate functionals. If a basis element comes from
coordinate \(i\), any desired partner functional can be represented
on the other two coordinates. Indeed projection onto those two is
injective on \(R_t\), since a relation on just one coordinate vanishes.
Expanding in the chosen basis in the first variable now realizes any
bilinear form on \(R_t\) using only off-diagonal blocks of \(J\).

For each \(t\) the determinant of this restriction is consequently a
nonzero polynomial in the available entries of \(J\). The empty
determinant is one. Their product is a nonzero polynomial of total
degree at most \(2N(N+1)^3\). Since the field is larger than the
degree, successive use of the univariate root bound gives a single
choice at which the product is nonzero.

Identify \(X=E\oplus E\). In \(X^3\) take
\[
 W_t=\bigoplus_{i=0}^2 \bigl(E_i(t_i)\oplus E_i(t_i)\bigr).
\]
Write \(w=(w_0,w_1,w_2)\) and denote the two layers of \(w\) by
\(w^{(1)},w^{(2)}\in E^3\). On \(X^3\oplus Y\) use the alternating
form
\begin{align*}
 \Omega((w,y),(w',y'))={}&
 J(w^{(1)},(w')^{(2)})+J((w')^{(1)},w^{(2)})\\
 &+\sum_{i=0}^1\bigl(y'_i(w_i)+y_i(w'_i)\bigr).
\end{align*}
The map \(\pi(w,y)=(\sum_i w_i,y)\) takes \(W_t\oplus Y\) onto
\(V\). Its kernel there is \(L_t=R_t\oplus R_t\), in the two
layers with \(y=0\). On \(L_t\) the matrix of \(\Omega\) has zero
diagonal blocks and mutually transposed off-diagonal blocks given
by \(J|_{R_t}\). Thus \(L_t\) is nondegenerate. Its orthogonal
complement inside \(W_t\oplus Y\) maps isomorphically onto \(V\),
even if \(\Omega\) is degenerate on the ambient space. Let \(s_t\)
be the inverse section and set \(F_t=s_t^*\Omega\).
At \(Ne_i\) only \(w_i=x\) can be nonzero among the three
coordinates. Since \(J\) vanishes within that summand the resulting
form is \(B_i\).

For \(t'=t+e_i\) in the grid, \(L_t\subset L_{t'}\) has codimension
two. Both sections are orthogonal to \(L_t\). Their difference
\(A=s_t-s_{t'}\) takes values in \(L_{t'}\cap L_t^\perp\), of
dimension two by nondegeneracy on \(L_t\). Since \(s_{t'}\) is
orthogonal to \(L_{t'}\), the cross terms vanish in
\[
 F_t-F_{t'}=(s_{t'}+A)^*\Omega-s_{t'}^*\Omega=A^*\Omega.
\]
This has rank at most two. Any two grid points can be joined
through their coordinatewise maximum by \(\|t-t'\|_1\) unit steps
staying in \(\mathcal T_N\). Rank subadditivity proves the bound.
\end{proof}

\subsection{From face forms to exact GHZ states}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:plane}]
Regard \(V\) as a binary space and apply the field
trace \(\operatorname{Tr}_{\mathbb F/\mathbb F_2}\) to each form.
This multiplies its rank by \(d\). Indeed the radical is unchanged
as a set, since any nonzero pairing can be given nonzero trace by
rescaling the test vector. Here the trace is nonzero as a functional
because its polynomial \(\sum_{j=0}^{d-1} z^{2^j}\) has degree below
\(2^d\). In a binary basis of \(X\) and the trace-dual basis of
\(X^*\), each traced evaluation is a dot product on
\(m=2Nd\) bits. Denote the traced corner forms by \(\bar B_i\).

On an original edge \(e\) with neighboring faces \(v,w\) use the
binary alternating form
\[
 L_e=\operatorname{Tr}_{\mathbb F/\mathbb F_2}
                   (F_{t(v)}-F_{t(w)}).
\]
Subtraction equals addition here. By Lemma~\ref{lem:plane-grid}
and \eqref{eq:plane-grid} its cost in Bell pairs satisfies
\begin{equation}\label{eq:plane-cost}
 a_e=\tfrac12\operatorname{rank}_{\mathbb F_2}L_e
 \le d\|t(v)-t(w)\|_1\le m\ell_e.
\end{equation}
In cyclic order around a helper the differences telescope to zero,
counting repeated faces by incidence. At \(T_i\) the two temporary
arcs leave an open chain of faces from \(p_j\) to \(p_k\). The sum
over original edges there is \(\bar B_j+\bar B_k\).

To see why these sums suffice, use the Pauli checks of
\cite[Lemma~10]{Nilsson}. The binary labels \(00,10,01,11\)
specify the Hermitian matrices
\(\mathsf I,\mathsf X,\mathsf Z,\mathsf Y\), respectively, in
standard Pauli notation. Two such matrices with labels
\((a,b),(a',b')\) commute up to the sign
\((-1)^{ab'+ba'}\). An alternating form of rank \(2a_e\) is a
sum of \(a_e\) forms
\[
 (\xi,\eta)\longmapsto
 \alpha(\xi)\beta(\eta)+\beta(\xi)\alpha(\eta)
\]
for binary functionals \(\alpha,\beta\). Indeed, split off the
plane of two vectors pairing to one and continue on its orthogonal
complement until only the radical remains. Allocate one Bell pair
per summand on \(e\). For a check indexed by \(\xi\in V\) use the
Pauli labeled by \((\alpha(\xi),\beta(\xi))\) on both ends.
The commutation signs of tensor products multiply, so their
exponents add.

At each terminal prepare \(m\) additional Bell pairs locally,
retaining one half of each pair for output. For
\(\xi=(x,y_0,y_1)\) in binary coordinates the labels on the
other halves, in terminal order, are
\[
 (x,y_1),\qquad (x,y_0),\qquad (x,y_0+y_1).
\]
These contribute the commutation forms \(\bar B_1,\bar B_0\)
and \(\bar B_0+\bar B_1\), respectively. Since \(\bar B_2=0\),
they cancel exactly the incident sums at the terminals.

For each of the \(3m\) coordinate vectors \(\xi\), let \(M_{a,\xi}\)
be the tensor product at laboratory \(a\) of the indicated Paulis
on incident edges and, at a terminal, on the local halves designated
for measurement. Each laboratory jointly measures its \(M_{a,\xi}\),
which commute by the vanishing of the local commutation forms.
Write \(P_\xi\) for the product of the same terminal Paulis on the
retained halves. The initial product \(|\Psi\rangle\) of Bell pairs
satisfies
\[
 \Bigl[\Bigl(\bigotimes_a M_{a,\xi}\Bigr)\otimes P_\xi\Bigr]|\Psi\rangle
   =(-1)^{r_\xi}|\Psi\rangle,
\]
where \(r_\xi\) counts pairs carrying
\(\mathsf Y\otimes\mathsf Y\). Indeed the two ends of every pair
carry the same Pauli, and only this choice has eigenvalue \(-1\)
on the standard Bell pair. The relation survives projection onto
any joint measurement outcome. If laboratory \(a\) broadcasts sign
\(\sigma_{a,\xi}\), the eigenvalue of \(P_\xi\) on that branch is
\((-1)^{r_\xi}\prod_a\sigma_{a,\xi}\). Dependencies among the
measured operators can restrict the possible sign lists. The formula
applies to every list of positive probability.

On each triple of output qubits the three coordinate checks give
\[
 \mathsf X\otimes\mathsf X\otimes\mathsf X,\qquad
 \mathsf I\otimes\mathsf Z\otimes\mathsf Z,\qquad
 \mathsf Z\otimes\mathsf I\otimes\mathsf Z.
\]
Local \(\mathsf Z\) on the first qubit and local \(\mathsf X\) on the
second and first qubits flip the respective signs independently. With
all signs positive the two parity checks leave just the span of
\(|000\rangle\) and \(|111\rangle\), and the first check fixes their
equal superposition.
The simultaneous output space is therefore one-dimensional, so the
outputs separate from the measured systems and give exactly
\(\mathrm{GHZ}_{2^m}\).

For rational capacities take a positive integer \(r\) for which
the block length \(b=rm/R_*\) is integral. By \eqref{eq:plane-cost},
repeating the protocol \(r\) times requires at most \(rm\ell_e=bc_e\) pairs
on each retained edge, an integer since \(N\ell_e\) is integral.
Increase \(r\) by a common factor if needed to clear denominators
on discarded edges as well. The output has \(rm=bR_*\) GHZ bits.

For real capacities and \(0<\varepsilon<1\), choose rational
\(c'_e\) between \((1-\varepsilon)c_e\) and \(c_e\) on every
edge, keeping zero capacities zero. All partition costs decrease
by at most the fraction \(\varepsilon\). The rational protocol
therefore gives a finite block of rate at least
\((1-\varepsilon)R_*\). Repeating whole blocks and ignoring any
remaining uses respects the supplies \(\lfloor bc_e\rfloor\)
at every block length \(b\). Letting \(b\) tend to infinity and
then \(\varepsilon\) to zero proves the claimed rate.
\end{proof}

\section{Four partial contractions of the crossed network}\label{sec:four}

We now bound the diagonal of a tensor on the three terminals of the
crossed network. The key is to group the four indices between two
parts of this network in two different ways. One grouping lets us
estimate the contribution of small singular values at the terminals.
The other exhibits a factorization through the central edge. Passing
between the two groupings costs a factor depending on the ranks left
after removing the small singular values.

Label the edges by
\[
 (1,2,3,4,5,6)=(Ar,As,Bs,Bq,Cp,Cr),\qquad
 (x,y,z,h)=(rs,ps,qr,pq).
\]
The edges joining \(\{r,A,s\}\) to \(\{B,q,p,C\}\) have labels
\(z,6,y,3\). The first matrix grouping below is \((z,6)\mid(y,3)\).
The grouping which exposes \(h\) is \((z,3)\mid(y,6)\).

Let \(E\) be the set of all ten edges. Give each edge an arbitrary positive
integer dimension, the same at its two ends. Put a complex array at
each vertex with one index for each incident edge and, at each of
\(A,B,C\), an extra output index in \(\{1,\ldots,K\}\).
For \(S\subseteq E\), let \(Y_S\) be the tensor obtained by multiplying
the seven arrays and summing over a common index at the two ends of
each edge in \(S\). There are no normalizing factors. The two ends of
each edge outside \(S\) remain independent free indices. In particular
\(Y=Y_E\) has just the three output indices.

Write \(\|\cdot\|_2\) for the Euclidean norm of an array, hence the
Hilbert--Schmidt norm of any of its matrix representations. Denote
the trace and operator norms of a matrix by \(\|\cdot\|_1\) and
\(\|\cdot\|_\infty\), respectively. Writing a set of edges as a string
of labels, put
\begin{equation}\label{eq:four-sets}
 \begin{aligned}
 S_1&=x12z56h,& S_2&=x12y34h,& S_3&=x125h,& S_4&=45,\\
 D_1&=\|Y_{S_1}\|_2,& D_2&=\|Y_{S_2}\|_2,&
 D_3&=\|Y_{S_3}\|_2,& D_4&=\|Y_{S_4}\|_2 .
 \end{aligned}
\end{equation}

\begin{theorem}[Four comparisons]\label{thm:four}
For all complex vertex arrays on the crossed network, all finite
edge dimensions and all \(K\ge 1\), the full contraction and the
four partial contractions in \eqref{eq:four-sets} satisfy
\begin{align}
 \left(\sum_{i=1}^K |Y_{iii}|^{2/3}\right)^6
 &\le D_1D_2D_3D_4,\label{eq:four-diag}\\
 \left(\sum_{i=1}^K |Y_{iii}|\right)^8
 &\le \|Y\|_2^4 D_1D_2D_3D_4.\label{eq:four-sum}
\end{align}
\end{theorem}

We shall use \eqref{eq:four-sum} for the GHZ overlap.
The exponent \(2/3\) in \eqref{eq:four-diag} arises when we eliminate
a weight depending on the three terminal rows with the same label.
Equality holds in both bounds if each array is supported at its
all-ones index.

\subsection{The four norms in matrix form}

We may suppose that each vertex array has Euclidean norm one.
Indeed, at each vertex both sides of \eqref{eq:four-diag} are
homogeneous of degree four in absolute value, and both sides of
\eqref{eq:four-sum} have degree eight. A zero array gives \(Y=0\).
We may also assume that all \(D_j>0\), since we can obtain \(Y\)
by contracting the remaining edges of any \(Y_{S_j}\).

Use \(a_1,\ldots,a_6\) for the coordinates on the six numbered edges
and use \(x,y,z,h\) also for the coordinates on the corresponding
helper edges. Write the three terminal arrays, with their output
indices fixed, as matrices
\[
 A_i(a_1,a_2),\qquad B_i^0(a_3,a_4),\qquad C_i(a_5,a_6).
\]
Write \(R_v\) for the array at helper \(v\). Group the helper indices
as follows, where a comma separates the row from the column.
\[
 \begin{aligned}
 L_{za_6,xa_1}&=R_r(z,a_6,x,a_1),\\
 M_{ya_3,xa_2}&=\overline{R_s(y,a_3,x,a_2)},\\
 V_{za_5,ya_4}&=\sum_h\overline{R_q(z,a_4,h)R_p(y,a_5,h)} .
 \end{aligned}
\]
In particular \(\|L\|_2=\|M\|_2=1\), and Cauchy--Schwarz in \(h\)
gives \(\|V\|_2\le1\). Set
\[
 B_i=(B_i^0)^*,\qquad b_i=I_y\otimes B_i,\qquad
 c_i=I_z\otimes C_i ,
\]
where \(I_y\) and \(I_z\) are the identities on the indicated indices.
The two matrices
\begin{equation}\label{eq:four-pair}
 F_i=L(I_x\otimes A_i)M^*,\qquad G_i=c_i^*Vb_i
\end{equation}
both have row \(za_6\) and column \(ya_3\).
With \(\langle G,F\rangle=\operatorname{tr}(G^*F)\) we have
\[
 Y_{iii}=\langle G_i,F_i\rangle .
\]
Indeed, \(F_i\) contracts \(r,A,s\) along \(x,1,2\), and
\(\overline{G_i}\) contracts \(B,q,p,C\) along \(4,h,5\).
The adjoint in \(B_i=(B_i^0)^*\) ensures that the latter contraction
uses the original entries of \(B_i^0\).

Define positive semidefinite matrices \(T,U\) on the two index
spaces and a scalar \(f_0\ge0\) by
\[
 T=\sum_i c_i^*VV^*c_i,\qquad U=\sum_i b_i^*V^*Vb_i,\qquad
 f_0^2=\sum_i\|F_i\|_2^2.
\]
Here and in the comparison norms the sums run over \emph{all} output
labels. By the unit normalizations,
\begin{equation}\label{eq:four-crude}
 f_0^2\le1,\qquad \operatorname{tr}T\le1,\qquad
 \operatorname{tr}U\le1 .
\end{equation}
For example,
\(\|F_i\|_2\le\|L\|_2\|A_i\|_\infty\|M\|_\infty\le\|A_i\|_2\)
and \(\|c_i^*V\|_2\le\|C_i\|_\infty\|V\|_2\le\|C_i\|_2\).
The same estimate for \(Vb_i\) gives the bound on \(\operatorname{tr}U\).

The first three partial contractions give
\begin{equation}\label{eq:four-costs}
 \begin{aligned}
 D_1^2&=\sum_{i,j}\|V^*c_j F_i\|_2^2
       =\sum_i\|T^{1/2}F_i\|_2^2,\\
 D_2^2&=\sum_{i,j}\|F_i b_j^*V^*\|_2^2
       =\sum_i\|F_iU^{1/2}\|_2^2,\\
 D_3^2&=f_0^2\operatorname{tr}T .
 \end{aligned}
\end{equation}
In the first line \(V^*c_jF_i\) has row \(y'a_4\) and column
\(ya_3\). The indices \(y'\) at \(p\) and \(y\) at \(s\) vary
independently because \(y\notin S_1\). The isolated array at \(B\)
contributes a factor one. In the second line it is the two ends of
\(z\) that vary independently, and \(C\) is isolated. In the third
line the contractions on \(x12\) and \(5h\) are on disjoint vertices,
giving the two lists \((F_i)_i\) and \((V^*c_j)_j\), again with \(B\)
isolated.

\subsection{A change of grouping at the central edge}

For the fourth comparison we need a trace norm. In the matrix
\(c_j^*Vb_i\), interchange the positions of the indices on edges
\(3\) and \(6\). Arrange the resulting matrices as blocks of \(H\),
with \(i\) on the row side and \(j\) on the column side. Thus
\[
 H_{iz a_3,jy a_6}=(c_j^*Vb_i)_{za_6,ya_3}.
\]
Define matrices with column index \(h\) by
\[
 (E_B)_{iz a_3,h}=\sum_{a_4}\overline{R_q(z,a_4,h)} B_i(a_4,a_3),
 \qquad
 (E_C)_{jy a_6,h}=\sum_{a_5}\overline{R_p(y,a_5,h) C_j(a_5,a_6)} .
\]
Contracting \(h\) gives \(H=E_BE_C^{\mathsf T}\), with an ordinary
transpose. Leaving its two ends independent gives
\begin{equation}\label{eq:four-central}
 \|H\|_1\le\|E_B\|_2\|E_C\|_2=D_4 .
\end{equation}
Indeed, the inequality is Hilbert--Schmidt Cauchy--Schwarz by trace
duality. For the equality, \(Y_{45}\) is the tensor product of the
conjugates of these two factors with the isolated unit arrays at
\(A,r,s\), up to ordering of indices.

The next estimate allows a separate restriction of each terminal
row. It keeps track of the cost of returning to the grouping in
\eqref{eq:four-pair}.

\begin{lemma}\label{lem:four-cross}
For each \(i\), let \(P_i^B,P_i^C\) be orthogonal projections on
the indices of edges \(3,6\), of ranks \(r_i^B,r_i^C\), respectively.
Replace \(B_i,C_i\) by \(B_iP_i^B,C_iP_i^C\) in \(b_i,c_i\) to obtain
\(b_i',c_i'\). For any nonempty subset \(\mathcal I\) of output
labels and any matrices \(Z_i\) of the shape of \(F_i\),
\[
 \sum_{i\in\mathcal I}
    |\langle (c_i')^*V b_i',Z_i\rangle|
 \le D_4 \max_{i\in\mathcal I}
       \sqrt{r_i^B r_i^C}\,\|Z_i\|_\infty .
\]
\end{lemma}

\begin{proof}
Let \(H'\) be the resulting block matrix. Its \(ij\) block satisfies
\[
 H'_{ij}=(I_z\otimes (P_i^B)^{\mathsf T}) H_{ij}
                 (I_y\otimes\overline{P_j^C}).
\]
The multipliers on the two sides are block diagonal contractions,
so \eqref{eq:four-central} gives \(\|H'\|_1\le D_4\).
Multiply block row \(i\) and block column
\(i\) by the same random sign, independently for different \(i\).
Each realization preserves the trace norm. The expectation is the
direct sum of the diagonal blocks, whence
\[
 \sum_i\|H'_{ii}\|_1\le D_4 .
\]

Consider a term \(uv^*\) of a singular value decomposition of
\(H'_{ii}\), with the positive singular value factored out.
Reshape the two unit vectors as matrices \(U_0(z,a_3)=u_{za_3}\)
and \(V_0(y,a_6)=v_{ya_6}\). Since \(u,v\) belong to the ranges
of the left and right projections above, these matrices have ranks
at most \(r_i^B,r_i^C\). Returning to the original grouping gives
entries \(U_0(z,a_3)\overline{V_0(y,a_6)}\) in row \(za_6\),
column \(ya_3\). This is \(U_0\otimes V_0^*\) up to a column
permutation. Its trace norm is
\[
 \|U_0\|_1\|V_0\|_1
 \le \sqrt{r_i^B r_i^C}\,\|U_0\|_2\|V_0\|_2
 =\sqrt{r_i^B r_i^C}.
\]
Summing with the singular values and using trace duality against
\(Z_i\) proves the lemma.
\end{proof}

\subsection{A weighted diagonal estimate}

We will use the first two comparisons to test \(B_i\) and \(C_i\)
in turn. The order matters. The estimate using \(D_2\) involves
\(U\), which was formed with all the original \(B_i\). We therefore
first set aside \emph{whole rows} of \(B\) with small operator norm.
Only after using \(D_2\) will we split the surviving rows of \(B\)
into singular components.

Put
\begin{equation}\label{eq:four-weights}
 \Lambda=(D_1D_2D_3D_4)^{1/4},\qquad
 w_i=\bigl(\|A_i\|_\infty\|B_i\|_\infty
                  \|B_i\|_2\|C_i\|_2\bigr)^{1/4}.
\end{equation}
If \(w_i=0\), one terminal row vanishes and \(Y_{iii}=0\).
We omit these labels from sums with a division by \(w_i\).
Our aim, still under unit normalization, is to prove
\begin{equation}\label{eq:four-weighted}
 \sum_{i:w_i>0}\frac{|Y_{iii}|}{w_i}\le\Lambda .
\end{equation}

\paragraph{Spectral decomposition.}
We first divide the joint indices \(za_6\) and \(ya_3\) into
spectral subspaces. For a positive integer \(k\) put
\(\delta=2^{-k}\) and require \(\delta\le \min(D_1,D_2)\).
Use the dyadic intervals \((\lambda/2,\lambda]\) from \(1\)
down to \(\delta^4\), followed by the residual interval
\([0,\delta^4]\). Thus the ordinary upper endpoints are
\(1,2^{-1},\ldots,2^{1-4k}\).
Take a spectral projection \(\Pi\) of \(T\) for one of these
intervals and a spectral projection \(\Theta\) of \(U\) for another.
Write \(\lambda,\mu\) for their upper endpoints, including for
residual intervals. These decompositions cover both spaces by
\eqref{eq:four-crude}.

Within the range of \(\Pi\), decompose by the left singular values
of \(\Pi L\), that is, by the spectrum of
\((\Pi LL^*\Pi)^{1/2}\) on that range. Use dyadic intervals as
above with residual interval \([0,\delta^2]\) this time. Let \(P\)
be one of the resulting projections, with upper endpoint \(\ell\).
Within the range of \(\Theta\) do the same for \(\Theta M\),
obtaining \(Q\) with upper endpoint \(m\). This order of compression
requires no commutation between \(T\) and \(LL^*\) or between \(U\)
and \(MM^*\). The residual projections include the kernels inside
the respective subspaces.

For this choice of four intervals set
\[
 X_i=PF_iQ,\qquad f^2=\sum_i\|X_i\|_2^2,\qquad
 g_P^2=\sum_i\|P c_i^*V\|_2^2,\qquad
 g_Q^2=\sum_i\|V b_i Q\|_2^2 .
\]
Since \(\|PL\|_\infty\le\ell\) and \(\|QM\|_\infty\le m\),
\begin{equation}\label{eq:four-band}
 \|X_i\|_\infty\le\ell m\|A_i\|_\infty,\qquad
 f\le f_0,\qquad
 \ell f g_P\le 2\sqrt2\,D_1,\qquad m f g_Q\le 2\sqrt2\,D_2 .
\end{equation}
To see the first product bound, suppose first that both left
intervals are ordinary. Then \eqref{eq:four-costs} gives
\[
 f^2\le\sum_i\|\Pi F_i\|_2^2\le 2D_1^2/\lambda .
\]
Also \(g_P^2=\operatorname{tr}(PT)\le\lambda\operatorname{rank}P\).
The squared singular values on this subspace are at least
\(\ell^2/4\), and their sum is at most \(\|L\|_2^2=1\).
Consequently \(g_P\le2\sqrt\lambda/\ell\). When only the \(T\)
interval is residual, this last estimate still holds, and \(f\le1\)
gives \(\ell f g_P\le2\delta^2\). When the singular interval is
residual, \(f,g_P\le1\) by \eqref{eq:four-crude}, so
\(\ell f g_P\le\delta^2\). Both bounds suffice by the choice of
\(\delta\). On the right one uses
\(\sum_i\|F_i\Theta\|_2^2\le2D_2^2/\mu\) on an ordinary \(U\)
interval and \(g_Q^2=\operatorname{tr}(QU)\le\mu\operatorname{rank}Q\).
The same rank and residual estimates apply because \(\|M\|_2=1\).

\paragraph{Three estimates by Hilbert--Schmidt duality.}
For each label with \(w_i>0\) define
\begin{equation}\label{eq:four-cutoffs}
 \alpha_i=\frac{\ell\Lambda w_i}{D_1},\qquad
 \beta_i=\frac{m\Lambda w_i}{D_2},\qquad
 \tau_i=\frac{\Lambda w_i}{D_3}.
\end{equation}
These choices balance four contributions. The first three bounds
each cost at most a constant times \(\Lambda\). The remaining
trace norm estimate will cost
\[
       \frac{D_4\ell m w_i^4}{w_i\alpha_i\beta_i\tau_i}
       =\frac{D_1D_2D_3D_4}{\Lambda^3}=\Lambda .
\]
The extra factor \(\|B_i\|_\infty\) in \(w_i^4\) comes from
testing whole rows first.

We bound \(\sum_i|\langle G_i,X_i\rangle|/w_i\) by four sums.
The first uses the labels with \(\|B_i\|_\infty\le\alpha_i\).
Since \(PX_i=X_i\), we can replace \(G_i\) in the pairing by
\(P c_i^*Vb_i\). Using \(\|b_i\|_\infty=\|B_i\|_\infty\) and then
Cauchy--Schwarz over the labels gives
\[
 \sum_{\|B_i\|_\infty\le\alpha_i}
   \frac{|\langle G_i,X_i\rangle|}{w_i}
 \le\frac{\ell\Lambda}{D_1} \sum_i\|P c_i^*V\|_2\|X_i\|_2
 \le\frac{\ell\Lambda}{D_1}g_P f\le 2\sqrt2\,\Lambda .
\]

On the remaining set \(\mathcal I=\{i:w_i>0,\ \|B_i\|_\infty>\alpha_i\}\), split
\(C_i=C_i^-+C_i^+\) at singular value \(\beta_i\), assigning
equality to the lower part. Use \(c_i^\pm=I_z\otimes C_i^\pm\).
Keeping \(B_i\) intact and using \(X_i Q=X_i\) gives
\[
 \sum_{i\in\mathcal I}
 \frac{|\langle(c_i^-)^*Vb_i,X_i\rangle|}{w_i}
 \le\frac{m\Lambda}{D_2}\sum_i\|Vb_iQ\|_2\|X_i\|_2
 \le \frac{m\Lambda}{D_2}g_Q f\le 2\sqrt2\,\Lambda .
\]
In particular we did not need to interchange \(Q\), which acts on
\(ya_3\), with any projection on \(a_3\).

Against \(C_i^+\), now split \(B_i=B_i^-+B_i^+\) at \(\tau_i\)
with the same endpoint convention, and write \(b_i^\pm=I_y\otimes
B_i^\pm\). If \(P_i^C\) is the right singular projection for
\(C_i^+\), then \((c_i^+)^*V=(I_z\otimes P_i^C)c_i^*V\). Hence
\[
 \begin{aligned}
 \sum_{i\in\mathcal I}
 \frac{|\langle(c_i^+)^*Vb_i^-,X_i\rangle|}{w_i}
 &\le \frac{\Lambda}{D_3}
       \sum_{i\in\mathcal I}\|(c_i^+)^*V\|_2\|X_i\|_2\\
 &\le \frac{\Lambda}{D_3}\sqrt{\operatorname{tr}T}\, f_0
 =\Lambda .
 \end{aligned}
\]
The product formula for \(D_3\) lets us use the full lists here,
without moving \(I_z\otimes P_i^C\) past \(P\).

\paragraph{The remaining singular values.}
If \(\mathcal I\) is nonempty, apply Lemma~\ref{lem:four-cross}
to \(Z_i=X_i/w_i\) and the right singular projections defining
\(B_i^+\) and \(C_i^+\). Their ranks satisfy
\[
 \sqrt{r_i^B}\le\|B_i\|_2/\tau_i,\qquad
 \sqrt{r_i^C}\le\|C_i\|_2/\beta_i
\]
by summing the squares of the retained singular values.
The operator norm in \eqref{eq:four-band} now gives
\[
 \begin{aligned}
 \sum_{i\in\mathcal I}
 \frac{|\langle(c_i^+)^*Vb_i^+,X_i\rangle|}{w_i}
 &\le D_4\max_{i\in\mathcal I}
 \frac{\ell m\|A_i\|_\infty\|B_i\|_2\|C_i\|_2}
      {w_i\tau_i\beta_i}\\
 &\le D_4\max_{i\in\mathcal I}
 \frac{\ell m w_i^4}{w_i\alpha_i\tau_i\beta_i}
 =\Lambda .
 \end{aligned}
\]
The second inequality uses the whole-row test
\(\|B_i\|_\infty>\alpha_i\). The equality follows by inserting
\eqref{eq:four-cutoffs} and \eqref{eq:four-weights}. No comparison
between the two thresholds \(\alpha_i\) and \(\tau_i\) is needed.

\subsection{Removal of the dyadic losses}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:four}]
For each choice of the four intervals, the bounds above add to at
most \((4\sqrt2+2)\Lambda<8\Lambda\). Summing \(X_i\) over the
choices reconstructs \(F_i\), since the projections at each stage
sum to the identity on the subspace being decomposed. The triangle
inequality therefore gives
\[
 \sum_i\frac{|Y_{iii}|}{w_i}
 \le 8(4k+1)^2(2k+1)^2\Lambda .
\]

Fix the original seven arrays and an admissible \(k\). Take their
\(n\)-fold tensor powers, grouping the \(n\) copies of each edge
index together. Each partial contraction is the corresponding
tensor power up to index order, so \(D_j\) becomes \(D_j^n\).
The choice \(nk\) is admissible because
\(2^{-nk}\le\min(D_1^n,D_2^n)\). The row of a terminal with output
label \((i_1,\ldots,i_n)\) is the tensor product of the corresponding
rows. Both matrix norms in \eqref{eq:four-weights} multiply, as do
the absolute diagonal entries. Thus
\[
 \left(\sum_i \frac{|Y_{iii}|}{w_i}\right)^n
 \le 8(4nk+1)^2(2nk+1)^2\Lambda^n .
\]
Taking \(n\)th roots and letting \(n\) tend to infinity proves
\eqref{eq:four-weighted} with constant one.

Finally put \(s_i=|Y_{iii}|\). By H\"older's inequality and the unit
normalizations,
\[
 \sum_i w_i^2
 \le \sum_i \|A_i\|_2^{1/2}\|B_i\|_2\|C_i\|_2^{1/2}
 \le
 \left(\sum_i\|A_i\|_2^2\right)^{1/4}
 \left(\sum_i\|B_i\|_2^2\right)^{1/2}
 \left(\sum_i\|C_i\|_2^2\right)^{1/4}=1 .
\]
Applying H\"older to \(s_i^{2/3}=(s_i/w_i)^{2/3}(w_i^2)^{1/3}\)
on the nonzero rows gives
\[
 \left(\sum_i s_i^{2/3}\right)^3
 \le \left(\sum_i s_i/w_i\right)^2\sum_i w_i^2\le\Lambda^2 .
\]
Squaring gives \eqref{eq:four-diag}. A last application of
H\"older, now to \(s_i=(s_i^{2/3})^{3/4}(s_i^2)^{1/4}\), yields
\[
 \left(\sum_i s_i\right)^4
 \le \left(\sum_i s_i^{2/3}\right)^3\sum_i s_i^2
 \le \Lambda^2\|Y\|_2^2 .
\]
This proves \eqref{eq:four-sum} after squaring and completes the
proof by homogeneity.
\end{proof}

\section{Testing the operation on four inputs}\label{sec:test}

\begin{proof}[Proof of Theorem~\ref{thm:cross}]
Put \(d_e=2^{bc_e}\), let \(d=\prod_{e\in E}d_e\) and write
\(d(S^c)=\prod_{e\notin S}d_e\). Consider the input which retains
the Bell pairs on \(S\) and replaces each remaining link \(e\)
by \(I/d_e\) at each end, independently. The original operation
still makes sense on this input. Write \(a_{s,S}\) for the
probability of the refined branch \(s\) on it, and \(a_s=a_{s,E}\).
For every \(S\),
\[
    \sum_s a_{s,S}\le1,\qquad \sum_s a_s=p .
\]

Use the matrix entries of the seven local factors in branch \(s\)
as the arrays of Section~\ref{sec:four}, suppressing \(s\) on \(Y\).
Then
\[
       a_{s,S}=\frac{\|Y_S\|_2^2}{d\,d(S^c)},\qquad
       q_s=\frac{|\sum_iY_{iii}|^2}{Kd},\qquad
       \sum_s q_s=pF ,
\]
where \(q_s\) is the target weight on the original input. Indeed a
retained edge contributes \(1/d_e\) after squaring. A replaced edge
gives two independent sums over basis states, each with weight
\(1/d_e\). This explains the second factor in the denominator of
\(a_{s,S}\).

Taking fourth roots in \eqref{eq:four-sum} gives
\[
 Kq_s\le a_s^{1/2}\prod_{j=1}^4 a_{s,S_j}^{1/8}
                      \prod_{e\in E}d_e^{u_e/8},
 \qquad u_e=\#\{j:e\notin S_j\}.
\]
Here are the multiplicities from \eqref{eq:four-sets}.
\[
\begin{array}{c|rrrrrr|rrrr}
 e&1&2&3&4&5&6&x&y&z&h\\ \hline
 u_e&1&1&3&2&1&3&1&3&3&1\\
 c_e&2&2&2&2&2&2&1&1&1&2
\end{array}
\]
The dot product of the two rows is \(31\). Equivalently the
four comparisons remove capacities \(5,5,8,13\), respectively. Summing over \(s\)
and applying H\"older with exponents \(2,8,8,8,8\) gives
\(KpF\le 2^{31b/8}\sqrt p\). Division by \(\sqrt p\) proves the
claim.
\end{proof}

\section{Concluding remarks}\label{sec:close}

Qian \cite[\S7, question (2)]{QianForest} asks about the full
tradeoff among rate, probability and fidelity when the helpers
contain cycles. For reliable protocols, which graphs with
three marked terminals attain the partition bound for \emph{every}
capacity vector? The right graph in Figure~\ref{fig:two} is planar. Deleting
\(A\) and suppressing \(B,C\) gives \(K_4\), and the path \(rAs\)
can be drawn alongside \(rs\). In the subdivision of \(K_4\),
\(B,C\) lie on opposite edges, so they cannot share a face even
before we restore \(A\). Thus a criterion based on planarity alone
would miss the obstruction.

Can different comparison inputs close the \(1/24\) gap?
Are there weights \(\gamma_S\ge0\) summing to one such that, for
all finite dimensions and arrays in Section~\ref{sec:four},
\[
 \left(\sum_i |Y_{iii}|\right)^2
       \le\prod_{S:\gamma_S>0}\|Y_S\|_2^{2\gamma_S},
 \qquad
 \sum_{S\subseteq E}\gamma_S\sum_{e\notin S}c_e\le\frac{23}{6}\,?
\]
Equation~\eqref{eq:four-sum} takes weight \(1/2\) on \(E\)
and \(1/8\) on each \(S_j\), at cost \(31/8\).
The calculation in Section~\ref{sec:test} with general weights
would bound \(K p^{1-\gamma_E}F\) by
\(2^{b\sum_S\gamma_S\sum_{e\notin S}c_e}\). Thus a positive answer
would match the known construction even for \(p=2^{-o(b)}\) and
\(F\to1\). A negative answer alone would leave the operational
question unsettled.

\section*{AI statement}
OpenAI's GPT-6.3 Astra and GPT-6, Anthropic's Claude Fable 5.2 and
Claude Opus 5.5, and Google's Gemini Carbon assisted with proof
development, exposition and mathematical review. The author takes
full responsibility for all mathematical results and the contents
of this manuscript.

\end{document}